\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=30mm,headheight=15pt,headsep=17pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{183854}
\definecolor{accent}{HTML}{106362}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,pdfauthor={Saman Farhat},pdftitle={Completing two rainbow columns while preserving a basis partition}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\sm}{\setminus}
\newcommand{\hd}[1]{\subsection*{#1}}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\pf}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par\smallskip}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Completing two rainbow columns while preserving a basis partition}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Completing two rainbow columns while preserving a basis partition},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Completing two rainbow columns while preserving a basis partition}{Saman Farhat}

\begin{abstract}
Let $P,Q$ be disjoint bases of a rank-$n$ matroid. Retain $n-s$ prescribed elements of each and supply $s$ further bases, where $2\le s\le n$. We show that each retained set can be completed by one element from every further basis, with disjoint choices, so that all unused elements partition into $s$ bases. The bound $s\ge2$ is necessary. The proof reduces to two further bases and compares three failed allocations in coordinates of a single basis. In particular, among $n$ disjoint bases of rank $n$ regarded as rows, we can extract two disjoint rainbow bases (one entry from every row) through any prescribed pair of distinct entries of one row, leaving a complement that is a union of $n-2$ bases.
\end{abstract}
\par

\section{Introduction}\label{intro}
Rota's basis conjecture starts from $n$ disjoint bases of a rank-$n$ matroid. Regard them as the rows of an array and call their elements entries. The conjecture asks for a partition of the entries into $n$ bases that each meet every row exactly once. Such a basis is called rainbow, and it is a column of the array. One rainbow basis is easy to find greedily, but already two disjoint ones are not immediate~\cite{MS}. The asymptotic packing theorem of Montgomery and Sauermann gives $(1-o(1))n$ disjoint rainbow bases.

We ask how much of two such bases can be prescribed in advance. Choosing a rainbow basis consumes one entry of each input row. A second such choice may depend on how the first was made. We also impose an additional requirement on the unused entries. They must still admit a partition into bases, although these bases may repeat row colors.

All matroids are finite. Elements are labeled by occurrence, so equal elements in different rows can be treated as distinct parallel copies. All input bases below are disjoint. A rainbow set meets each row at most once, and a basis with no color requirement will be called ordinary.

\begin{theorem}\label{main}
Let $P,Q,D_1,\ldots,D_s$ be bases of a rank-$n$ matroid, $2\le s\le n$. Fix $U\subset P$ and $V\subset Q$ with $|U|=|V|=n-s$. There exist distinct $b_i,c_i\in D_i$ for every $i$ such that
\[
 U\cup\{b_1,\ldots,b_s\},\qquad V\cup\{c_1,\ldots,c_s\}
\]
are bases and the remaining labels partition into $s$ bases.
\end{theorem}
The remaining labels are those of $P,Q,D_1,\ldots,D_s$ that the two displayed bases do not use: the $s$ entries of $P$ outside $U$, the $s$ entries of $Q$ outside $V$ and $n-2$ entries of each $D_i$. We call $U,V$ the cores and the two displayed bases the targets. The theorem thus repartitions the entries of $s+2$ bases into $s+2$ bases. Each target contains a prescribed core and one entry from each row $D_i$. The other $s$ bases are ordinary.

The hypothesis $s\ge2$ cannot be dropped. For $s=1$ take three copies of a rank-two coordinate basis as $P,Q,D_1$ and retain the first coordinate in each of $P,Q$. Both targets need the sole second coordinate of $D_1$.

\begin{corollary}\label{rain}
For $n\ge2$, given $n$ bases of rank $n$ as rows and distinct entries $e,f$ of one row, there are two disjoint rainbow bases containing $e,f$, respectively, whose complement partitions into $n-2$ bases.
\end{corollary}

In the proof, $e$ and $f$ are separated by one symmetric exchange with a second row. The two changed rows supply the cores, with $e$ and $f$ in different cores, and the other $n-2$ rows are the $D_i$. The proof constructs the pairs by successive exchanges, each of which can be made in several ways. Counting the choices gives at least
\[
 n(n-1)^2\prod_{s=3}^{n-2}\lfloor s^2/4\rfloor
\]
ordered pairs of disjoint rainbow bases whose complement partitions into bases, for $n\ge4$ (Section~\ref{counting}).

The complement is required to be a union of bases, but these bases are ordinary and have no row requirements. If they could also be chosen rainbow, Rota's conjecture would follow \cite{HR}. Our question thus concerns what remains after two prescribed choices. The packing theorem prescribes no entries and leaves some unused. A two-row completion result in~\cite{Davis} also completes two rows of an array, but under a common reference-basis condition on the other rows, and there every column becomes a basis. Here the prescribed sets can have unrelated spans and only two columns have color requirements.

The idea of imposing requirements on the actual labels available for an exchange is motivated by the note on required and forbidden labels~\cite{Mira}. We use ordinary matroid partition throughout. Every existence statement is an instance of Edmonds' criterion~\cite{Ed}, applied to the unused labels with the cores and the prescribed entries contracted. The hard case is $s=2$; two symmetric exchanges with one row reduce $s$ by one, so every larger $s$ reduces to it. In that case a hypothetical failure forces opposite matchings between two pairs of directions, where a direction is a parallel class over a core. Allowing a fresh repartition of the remainder in each of three trials produces incompatible rank inequalities. Section~\ref{exchange} recalls the partition test and symmetric exchange.

\section{Allocation and exchange}\label{exchange}
Write $r$ for rank, $\cl$ for closure, and $r_A(S)=r(A\cup S)-r(A)$ for rank over $A$, which is the rank of $S$ after contracting $A$. In sets we use $+$ for union or adjunction and $-$ for deletion. Submodularity is the inequality $r(S_1)+r(S_2)\ge r(S_1\cup S_2)+r(S_1\cap S_2)$.

For an independent set $D$ spanning $a$, the support of $a$ over $D$ is the least subset spanning $a$. It exists since any two spanning subsets $S_1,S_2$ of $D$ have spanning intersection, by submodularity. Indeed $r(S_1)+r(S_2)=r(S_1\cup a)+r(S_2\cup a)\ge r(S_1\cup S_2\cup a)+r((S_1\cap S_2)\cup a)=r(S_1\cup S_2)+r((S_1\cap S_2)\cup a)$, while $r(S_1)+r(S_2)=r(S_1\cup S_2)+r(S_1\cap S_2)$ since $D$ is independent. Hence $a\in\cl(S_1\cap S_2)$. For $a$ in $\cl(D)$ but outside a basis $D$, its support consists of the $d$ with $D-d+a$ a basis: $a$ lies in $\cl(D-d)$ for every $d$ outside the support and for no $d$ in it. Use $\operatorname{supp}_D(T)$ for the union of the supports of members of $T$.

\hd{The partition test}
We recall the matroid union criterion~\cite{Ed}. For matroids with rank functions $r_1,\ldots,r_k$ on one supply, allocation into independent parts is possible exactly when every subset $Z$ satisfies
\[
                          |Z|\le\sum_i r_i(Z).                 \tag{1}
\]
Necessity follows by counting. For sufficiency use induction on the supply size. Call a set tight if it satisfies (1) with equality. Allocate a nonempty proper tight set $Z$ first if one exists. By induction it splits into independent parts, and tightness forces the part in the $i$th matroid to have $r_i(Z)$ elements, so the parts span it in their respective matroids. Contract the parts. For a set $W$ in the rest of the supply, the right side of (1) for $W\cup Z$ exceeds $|Z|$ by at least $|W|$, and it exceeds the right side for $W$ after contraction by exactly $|Z|$. So the inequalities persist, and induction applies to the rest. Otherwise every nonempty proper subset has at least a unit to spare. Choose any label, assign it where it is a nonloop and contract it there. Each nonempty remaining inequality loses at most one on the right, and had at least a unit to spare. The empty supply starts the induction.

Requiring an independent set in one part amounts to contracting it there and removing its labels from the available supply. A slot for just one member of a list uses rank one on that list and has loops elsewhere. In our applications the largest possible sizes of the parts add up to the size of the supply. Any allocation then makes every part as large as possible.

\hd{Ordinary exchange}
By multiple symmetric exchange~\cite{W}, a specified subset of one basis can be exchanged with some equal-sized subset of a disjoint basis while preserving both. Indeed partition the second basis between contractions by the two complementary parts of the first. For complementary sets $S,T$ in the first basis and $F$ in the second, submodularity gives $r(S+F)+r(T+F)\ge n+|F|$. Thus (1) holds, and the two capacities sum to $n$. The case of one element is the symmetric exchange of a single pair: for bases $P$ and $D$ and $x\in P$, some $d\in D$ exchanges with $x$, meaning that $P-x+d$ and $D-d+x$ are both bases.

For later use, if one removes two elements of a basis $D$ to insert an independent pair $Z$, call the pairs that work feasible deletions for $Z$. They are the bases of a rank-two matroid on $D$, which we call the deletion matroid for $Z$. It is the dual of the restriction to $D$ of the contraction by $Z$. An element $d$ is a nonloop of this dual precisely when $D-d$ still spans after contraction, equivalently when $D-d+Z$ spans before contraction. The latter means that $D-d+z$ is a basis for some $z\in Z$, by extension of independent sets. Thus its nonloops are $\operatorname{supp}_D(Z)$, and a pair is a feasible deletion exactly when it consists of two nonloops that are not parallel.

\subsection*{One vacancy on each side}
The following test is used throughout. Take two disjoint bases, delete $x$ in one and $u$ in the other, and let $H,K$ be the hyperplanes spanned by the respective remaining entries. Let $B$ be a basis disjoint from both. Each hyperplane has one vacancy, since one more element makes it a basis. The two vacancies can be filled from $B$, leaving a basis with $x,u$, exactly when
\[
                  r(G+x+u)=|G|+2,\qquad G=B\cap H\cap K .
\]
Necessity holds since no member of $G$ can enter a vacancy. For sufficiency use (1) on the supply $B$ with the contraction by $x,u$, a slot for the list $B\cap H$ and a slot for the list $B\cap K$. The three parts can take at most $n-2,1,1$ labels, so an allocation leaves exactly two entries of $B$ for the vacancies. On $F\subseteq B$ we need
\[
      r(F+x+u)\ge |F|+2-\mathbf1_{F\not\subseteq H}
                         -\mathbf1_{F\not\subseteq K},
\]
where $\mathbf1_{\mathcal E}$ is $1$ if the statement $\mathcal E$ holds and $0$ otherwise. For $F$ in both hyperplanes this follows from the proposed condition, since then $F\subseteq G$. If $F$ lies in just one of them, the entry deleted there raises rank, because it lies outside that hyperplane. Otherwise independence of $F$ suffices.

Suppose the test fails. Then $x,u$ are nonloops parallel over $G$. Neither lies in $\cl(G)$, because $\cl(G)\subseteq H$ and $x\notin H$, and similarly $u\notin K$; as the test fails, $r(G+x+u)=|G|+1$. Neither can belong to the other hyperplane, since $x\in K$ would give $u\in\cl(G+x)\subseteq K$, putting the deleted entry $u$ back in its own hyperplane; likewise $u\notin H$. Hence their direct exchange preserves both bases. They remain parallel over $B\cap H$ and over $B\cap K$, since $G\subseteq B\cap H$ and $u\notin\cl(B\cap H)$, and similarly with $K$ in place of $H$. We refer to these consequences as the conclusion of the failed test.

\begin{lemma}[Three available labels]\label{three}
Suppose $U+x+z_1$ and $V+z_2+z_3$ are disjoint bases. With another disjoint basis $B$ we can complete each core with one of the $z_i$ and one entry from $B$, leaving a basis. That is, there are distinct $i,j$ and distinct $b,b'\in B$ such that $U+z_i+b$ and $V+z_j+b'$ are bases and $(B-b-b')+x+z_k$ is a basis, where $k$ is the third index.
\end{lemma}
\pf
Suppose this is impossible. Consider a state in which the four labels are split as $U+x+z_i$ and $V+z_j+z_k$. Try to delete $x$ and either $z$ opposite. By the failed test we can always swap them. Each swap changes sides and permits either other index, so all six states occur: $x$ can be on either side with any of the three indices. For instance the successive labels sharing a side with $x$ can be $z_1,z_2,z_3,z_1,z_2,z_3$, with $x$ alternating sides. All pairs among $x,z_1,z_2,z_3$ now complete $U$.

Put $D=\cl U$, $H_i=\cl(D+z_i)$ and $B_i=B\cap H_i$. The three hyperplanes are distinct, since $U+z_i+z_j$ is a basis for $i\ne j$, so $H_i\cap H_j=D$ for $i\ne j$. Apply the failed test to $x$ beside $z_i$ and $z_j$ opposite it. For every $i\ne j$, $x,z_j$ are parallel over $B_i$.

For distinct $i,j$ the support of $x$ in $B$ must be contained in $B_i\cup B_j$. Otherwise $(B_i\cup B_j)+x$ is independent. For the third index $l$, both $B_i+x$ and $B_j+x$ span $z_l$. Uniqueness of support puts $z_l$ in the span of $(B_i\cap B_j)+x$: over $B+x$, the support of $z_l$ is contained in both $(B_i+x)$ and $(B_j+x)$. Since $B_i\cap B_j\subseteq D$, this contradicts independence over $D$.

Outside $D$ each element lies in at most one of these three hyperplanes. The intersection of all three pairwise unions therefore forces the support of $x$ into $B\cap D$, hence into $D$. That is impossible, since $x\notin\cl D$. This proves the lemma.\done

\section{Reduction to two donors}\label{reduction}
We first reduce to the case $s=2$. For $s>2$ take $D_s$ and use multiple symmetric exchange to trade $\lfloor s/2\rfloor$ entries of $P-U$ with it: for a suitable set of $\lfloor s/2\rfloor$ entries of $D_s$, exchanging the two sets leaves $P$ and $D_s$ bases. The changed $P$ now contains $\lfloor s/2\rfloor$ entries of $D_s$. Exchange all $s$ elements of $Q-V$ with the changed $D_s$. Of the $s$ arrivals in $Q$, at most $\lfloor s/2\rfloor$ came from $P$, so at least $\lceil s/2\rceil$ arrivals in $Q$ come from the original $D_s$. Fix one entry of that row in each target, one arrival in $P$ and one arrival in $Q$, add them to the respective cores, and set the residual basis aside. The two changed bases and the untouched donors satisfy the same hypotheses with $s-1$: each core has grown by one entry, so each of $P$ and $Q$ has one fewer entry outside its core, and one donor has become an ordinary basis. This proves the reduction. Repeating it we reach $s=2$, and it remains to prove the theorem in that case.

Henceforth write $P=U+X$, $Q=V+Y$ with $X=\{x_1,x_2\}$ and $Y=\{y_1,y_2\}$, and let $B,C$ be the two remaining bases, called donors. Put $O=X+Y$. We call its four members old labels, and $X$ and $Y$ the old pairs. The positions of $X$ in $P$ and of $Y$ in $Q$ are the open positions of the targets.

\section{The structure forced by failure}\label{structure}
Assume Theorem~\ref{main} fails for the two donors. We first show that no redistribution of $P,Q$ and one donor into three bases keeping both cores in place can put three or more of that donor's entries in the open positions. Otherwise let $x_0$ be the fourth entry there. It is an old label or an entry of the donor, and after interchanging the cores if necessary the three changed bases and the other donor satisfy the hypotheses of Lemma~\ref{three}: designate three of the donor's entries in the open positions as the $z$ labels, take $x_0$ as $x$ and the other donor as $B$. The lemma completes both cores from the $z$ labels and the other donor, and the third basis of the redistribution is set aside. This solves the theorem with $s=2$, contrary to our assumption.

The contraction by $U$ has rank two. Its nonloops, the entries outside $\cl U$, are grouped into parallel classes, called directions over $U$. The hyperplane of direction $h$ is $H_h=\cl(U+b)$ for any entry $b$ of that direction; it does not depend on $b$. Say that an entry $b$ completes $U$ if $U+b$ is a basis. An entry completes $U$ exactly when it is a nonloop, two nonloops complete $U$ together exactly when their directions differ, and the hyperplanes of two different directions meet in $\cl U$. Similarly use $K_j$ over $V$. A donor label $b$ is active over $U$ if it can be exchanged with some member of $X$ while preserving both $P$ and its donor as bases, that is, if $P-x_i+b$ and its donor with $b$ replaced by $x_i$ are bases for some $x_i\in X$. Define activity over $V$ using $Q,Y$. A direction is active if it contains an active label.

\hd{One active label}
Given an active $b$ in $C$ over $U$, choose $x_i$ witnessing its activity, and exchange $x_i$ symmetrically with $b$. Then exchange $Y$ with the changed $C$. If both new arrivals at $V$ are original members of $C$, we have three entries of $C$ in the open positions, and the preceding argument applies, with $B$ as the other donor.

Otherwise the two arrivals are $x_i$ and some original $c\in C$, and the basis set aside is $C-b-c+Y$. The open positions now hold $x_{3-i},b$ and $x_i,c$. Try to remove both $X$ entries now, one in each target, using $B$. Success would leave exactly one original $C$ label and one $B$ label in each target, with $C-b-c+Y$ and the rest of $B$ together with $X$ as the two remaining bases. So the test must fail. The conclusion of the failed test is that both entries of $X$ avoid $H_b=\cl(U+b)$ and that $X$ is parallel over $B\cap H_b$. In particular the active direction differs from both old ones, the directions of $x_1$ and $x_2$. This conclusion holds after either interchange of the donors or of the cores.

\hd{Why there are just two directions}
Let $h$ be an active direction in $C$ over $U$. The supports of $x_1,x_2$ in $B$ agree outside $H_h$. Indeed $\cl(B-d)$ contains $B\cap H_h$ for $d$ outside $H_h$, and hence spans either both or neither of $X$ by the preceding test. Some support member must lie outside $H_h$, since $h$ differs from both old directions. Every such member is active in $B$: it lies outside $\cl U$, it can replace at least one of $X$ in $P$ because its direction differs from at least one old direction, and since it is in both supports, either old label can replace it in $B$.

Suppose $C$ has two active directions $h,k$. Both supports in $B$ are contained in $B\cap(H_h\cup H_k)$. Otherwise one member $x$ of $X$ has a support that leaves this set, and by the preceding paragraph such a member lies in both supports. Adjoining $x$ to the set gives an independent set. The other entry belongs to the span of the adjoined one with $B\cap H_h$ and also with $B\cap H_k$. By uniqueness of support it is spanned over $B\cap\cl U$ by the adjoined entry alone, since the two spans meet in $(B\cap\cl U)+x$. This contradicts independence of $X$ over $U$.

Both directions must occur, as $X$ has rank two over $U$ and the supports cannot be confined to one hyperplane. Every support member outside $\cl U$ can replace either old label at $U$, since its direction is $h$ or $k$ and differs from both old directions. Membership in a support allows the reverse replacement for at least one of those labels, so the member is active. Thus $B$ has precisely $h,k$ as active directions; every active label of $B$ lies in a support, by the definition of activity. Reversing roles gives the same conclusion for $C$ and its supports.

It remains to exclude just one active direction in each donor. Each has at least one by symmetric exchange. If each has just one, the directions are different by the first paragraph. With $h$ the direction in $C$, every support member in $B$ outside $H_h$ has the sole other active direction $k$. Any support member in $H_h$ outside $\cl U$ would also be active since $h$ differs from both old directions. Hence both supports in $B$ are contained in $H_k$, impossible. The same proof holds over $V$. We have shown that each donor has exactly two active directions over each core, the same two for both donors.

\hd{Opposite matchings}
Number the two active directions on each side by $0,1$. For $D=B,C$ and $Z=X,Y$, put an edge $ij$ in the bipartite graph $G_D(Z)$ if distinct labels $a,d\in D$ have directions $i$ over $U$ and $j$ over $V$, respectively, and $D-a-d+Z$ is a basis. The left vertices are the active directions over $U$ and the right vertices those over $V$. We call $(a,d)$ witnesses of the edge.

Return to the construction starting with $b\in C$ and ending with $C-b-c+Y$. The pair $b,c$ witnesses an edge of $G_C(Y)$, since $c$ completes $V$ with $x_i$ and belongs to the support of $Y$ in $C$. Thus $c$ has an active direction over $V$ by the direction argument above, with the cores interchanged: every member of the support of $Y$ in a donor that lies outside $\cl V$ has an active direction over $V$. Starting with each active $U$ direction in $C$ shows that $G_C(Y)$ covers both left vertices. Likewise $G_B(X)$ covers both right vertices by starting with the active $V$ directions in $B$.

An edge $ij$ of $G_C(Y)$ and an edge $(1-i)(1-j)$ of $G_B(X)$ would give two arrivals in distinct directions at each target, hence a solution. Indeed their witnesses leave two bases, one with $Y$ and one with $X$. So $G_C(Y)$ is disjoint from the second graph rotated by a half-turn, which replaces each edge $ij$ by $(1-i)(1-j)$. The first and rotated second graphs each have at least two edges, since the first covers both left vertices and the rotated second covers both right vertices. They partition the four edges, so each must cover both sides. Each is therefore a perfect matching, unchanged under the half-turn. Reverse the roles of the donors for the other two graphs.

\section{The same matching for both old pairs}\label{oldspan}
Fix a donor $D$, and write $D'$ for the other one. Put $J_D=D\cap\cl U\cap\cl V$. We first show
\[
       \cl(J_D+X)=\cl(J_D+Y),\qquad
              r_U(Y)=r_V(X)=2.                              \tag{2}
\]

Every member of $\operatorname{supp}_D(Y)$ outside $\cl U$ has one of the two active directions over $U$. Otherwise use it as the first deletion for inserting $Y$ in $D$. It can be paired with a deletion of active direction over $V$. Indeed the two $V$ directions occur among feasible deletions, by the support argument of Section~\ref{structure} with the cores interchanged, and two deletions of different $V$ directions can be chosen together for $Y$. To see the latter directly, exchange all of $Y$ with $D$ by Section~\ref{exchange}. Both arrivals must complete $V$ and are in the support of $Y$. At least one of this pair is not parallel in the deletion matroid to the proposed first deletion, since the two form a basis of that rank-two matroid and a nonloop is parallel to at most one member of a basis.

The proposed deletion can therefore be sent to $U$ and its partner to $V$. In the other donor use $G_{D'}(X)$ to obtain an edge with the opposite $V$ direction; it exists because $G_{D'}(X)$ covers both right vertices. Both cores are now completed, since the first deletion had a third $U$ direction. The two residual bases are supplied by the edge witnesses. This contradicts failure. Interchanging the cores gives the same assertion for $X$ over $V$.

\hd{Forcing the old span}
Keep $x\in X$ with $U$, and write $x'$ for the other member of $X$. Try to put $Y+x'$ into the ordinary remainder, using $D$ to finish all three bases. Success would put three members of $D$ in the two targets, which Lemma~\ref{three} rules out. So (1) must fail for the contractions by $Y+x',U+x,V$, with $Y+x'$ assigned to the first part in advance. Their capacities sum to $n$, as the three parts can take $n-3$, $1$ and $2$ entries of $D$. For $F\subseteq D$ the first term of the right side of (1) is $|F|+r_F(Y+x')-3$, the rank of $F+Y+x'$ with the three labels $Y+x'$ charged to the first part. Hence failure gives
\[
      r_F(Y+x') + r_{U+x}(F)+r_V(F)<3.                       \tag{3}
\]
This includes the possibility that $Y+x'$ is dependent, when the empty set witnesses failure.

We can restrict $F$ in (3) to $\operatorname{supp}_D(O)$. Indeed put $S=\operatorname{supp}_D(O)$, $F_0=F\cap S$. Every old label lies in $\cl(D)$ by symmetric exchange, hence in $\cl S$ by the definition of the support. The set $F-F_0$ is independent over $S$ as part of $D$. Since $\cl S$ contains $F_0+Y+x'$, adding $F-F_0$ increases both $r(F_0+Y+x')$ and $r(F_0)$ by the same amount. Thus $r_F(Y+x')=r_{F_0}(Y+x')$. The other two terms can only fall.

Since $r(F+Y)+r(F+V)\ge r(F)+n$ by submodularity and $V+Y$ is a basis, we have $r_F(Y)+r_V(F)\ge2$. Hence (3) implies $F\subseteq\cl(U+x)$, because $r_F(Y+x')\ge r_F(Y)$ leaves $r_{U+x}(F)$ smaller than $1$. The support arguments above exclude the direction of $x$ from all the relevant supports. Thus $F\subseteq\cl U$. In particular $x'$ lies outside $\cl F$. Equality in the bound for $Y$ now forces
\[
           x'\in\cl(F+Y),\qquad r_F(Y)+r_V(F)=2.
\]
Doing this separately for the two choices of $x'$ shows $X\subseteq\cl(U+Y)$ and hence $r_U(Y)=2$. Consequently $r_F(Y)=2$ in each trial, so $r_V(F)=0$ and $F\subseteq J_D$. This proves $X\subseteq\cl(J_D+Y)$. The two pairs both have rank two over $J_D$, giving the equality in (2). Interchange the roles for $r_V(X)=2$.

For deletions of labels outside $J_D$ the two tests for inserting $X$ and $Y$ are identical, by (2): if $d_1,d_2\notin J_D$ then $J_D\subseteq D-d_1-d_2$, and $D-d_1-d_2$ spans one old pair exactly when it spans the other. The witnesses of an edge lie outside $\cl U$ and $\cl V$, hence outside $J_D$. Thus $G_D(X)=G_D(Y)$. Write $G_D$ for their common matching. Also
\[
  \operatorname{supp}_D(X)\sm J_D
       =\operatorname{supp}_D(Y)\sm J_D=:T_D.                  \tag{4}
\]
Indeed for $d\notin J_D$, the hyperplane $\cl(D-d)$ contains $J_D$ and spans one pair exactly when it spans the other.

\section{Three proposed transfers}\label{trials}
Number the active directions so that $G_C$ is the diagonal matching and $G_B$ the other one. Choose $a,b\in C$ witnessing edge $00$ in $G_C$. Thus $a$ has $U$ direction zero and $b$ has $V$ direction zero. We can insert either old pair after deleting $a,b$. In particular,
\[
                        R=(C-a-b)+X
\]
is a basis. Keep this very same $R$ throughout the comparison below.

\hd{The trials}
In a trial choose two fixed entries in one donor $E$ witnessing edge $ij$ in $G_E$. Put the first beside $U$, the second beside $V$. Fill the two remaining positions with distinct entries of the other donor $D$. We need one outside $H_i$ and one outside $K_j$, so that the arrivals at each target have distinct directions. Repartition the entire unused supply into two ordinary bases. We consider three trials. In the table, the first list consists of the entries of $D$ that can go beside $U$, and the second list of those that can go beside $V$.
\[
\begin{array}{c|cc|c|cc}
 \text{trial}&E&D&\text{fixed edge}&\text{first list}&\text{second list}\\ \hline
 F&C&B&00\ (a,b)&B\sm H_0&B\sm K_0\\
 G&B&C&01&C\sm H_0&C\sm K_1\\
 L&B&C&10&C\sm H_1&C\sm K_0
\end{array}
\]
In $G$ and $L$ choose any witnesses for the indicated edges. They need not share a label. They need not produce the same ordinary partition. For each trial we write its name also for the flat that would witness failure.

\hd{Why the remainder matters}
An attempt to put each of $X,Y$ separately into a different donor can fail through the opposite matchings. The trial instead uses both ordinary parts on all the labels left over. A failed trial must therefore have a rank obstruction even to that joint allocation.

\hd{What a failed trial forces}
\lab{Trial lemma}Remove the two fixed representatives from $E$ to leave $E^-$. If a trial fails, there is a flat $T$ containing $O$ such that
\[
 \begin{aligned}
       |D\cap T\cap H_i\cap K_j|&=r(T)-1,\\
                    |E^-\cap T|&=r(T)-2.
 \end{aligned}\tag{5}
\]

\pf Use (1) on $E^-\cup D\cup O$, with two ordinary parts and the two rank-one lists of the trial. A violating set must miss \emph{both} lists. Indeed either list alone can be satisfied with two ordinary bases and one arbitrary singleton. Put $Y$ into $E^-$ and symmetrically exchange $X$ with $D$. Of the two deleted entries from $D$ at least one lies outside $H_i$, since they complete $U$. The first list takes that entry, the two bases are $E^-+Y$ and the rest of $D$ with $X$, and the other deleted entry is the singleton. Interchanging the old pairs gives the allocation satisfying the second list. A violating set $W$ has $|W|>2r(W)+r_1(W)+r_2(W)$, where $r_1,r_2$ are the ranks of the two lists, while it has at most $r(W)$ entries in each basis of an allocation and at most two among the singletons. For a set meeting just one list use the allocation satisfying the other list: its entry in that list is not in $W$, so $W$ has at most $2r(W)+1$ entries, fewer than the $2r(W)+2$ that it needs. These allocations also rule out a violating set meeting both lists, which would need at least $2r(W)+3$ entries.

Take the closure $T$ of a violating set $W$. Put $h=|T\cap O|$ and let $p,q$ be the deficits in the first and second lines of (5), respectively, relative to $r(T)$, that is, $p=r(T)-|D\cap T\cap H_i\cap K_j|$ and $q=r(T)-|E^-\cap T|$. The rank of $W$ is $r(T)$. Its parts in $E^-$ and in $D$ are independent, so $W$ contains an old label and $h>0$. Since it misses both lists, $2r(T)<|W|\le 2r(T)-p-q+h$, giving $p+q<h$.

If $h>0$, then $q\ge1$ because either old pair extends $E^-$ to a basis. A whole old pair in $T$ gives $q\ge2$. An $X$ member in $T$ gives $p\ge1$ because $X$ avoids $H_i$. Thus $h=1$ is impossible, since $q\ge1$ contradicts $p+q<1$. For $h=2$ there is either a whole pair or an $X$ member and the two lower bounds sum to at least two. For $h=3$ there are both. We must have $h=4$, $p=1$, $q=2$.\done

All labels of $D$ on the first line are retained only for the count. The flat may contain additional $D$ labels. We do not assume they are absent.

\section{A common basis for three different obstructions}\label{coordinate}
Suppose all three trials fail, and use their respective flats $F,G,L$, of ranks $f,g,l$. Thus $F,G,L$ contain $O$. Define
\[
 \begin{aligned}
   M&=B\cap F\cap H_0\cap K_0,\\
   A&=C\cap G\cap H_0\cap K_1,\\
   Z&=C\cap L\cap H_1\cap K_0 .
 \end{aligned}
\]
Their sizes are $f-1,g-1,l-1$, respectively, by (5), and $(C-a-b)\cap F$ has $f-2$ entries. Each of $M,A,Z$ is independent, as part of a basis.

\lab{Coordinate lemma}All three flats are spanned by their entries in $R=(C-a-b)+X$. Moreover $A\cup Z$ spans $G\cup L$ and $M\cup X$ spans $F$.

\pf For $F$, use the second count of (5) and the fact that $X\subset F$: the entries of $R$ in $F$ include $(C-a-b)\cap F$ and $X$, a set of $f$ entries that spans $F$. The set $A$ excludes $b$ since $b$ has $V$ direction zero and therefore lies outside $K_1$. If $a$ also lay outside $A$, then $R$ would have $g+1$ entries in $G$, from $A$ and $X$. Thus $a\in A$. Likewise $a\notin Z$ and $b\in Z$. We have
\[
 R\cap G=(A-a)\cup X,\qquad R\cap L=(Z-b)\cup X ,
\]
since the sets on the right are contained in $R$ and have $g$ and $l$ entries. Their union is an independent spanning set for $G\cup L$, of size $|A\cup Z|$; removing $a,b$ and adjoining $X$ keeps the size. But $A\cup Z$ is itself independent in $C$ and is contained in $G\cup L$. Hence it has the required span. Finally $M$ lies in $H_0$ and $X$ lies outside it, so adjoining $X$ gives the full rank $f$.\done

We call a flat spanned by its entries in a fixed basis a coordinate flat of that basis, and call these entries its coordinates. Joins of such flats are spanned by unions of their coordinates, and intersections by intersections of their coordinates. This follows immediately from uniqueness of supports: the support of an entry of a coordinate flat is contained in its coordinates. It is essential here that $R$ has been kept the same.

\hd{The contradiction of one rank}
Write $F+G$ for the union when taking ranks. Put $I=A\cap Z$. The coordinate description of Section~\ref{coordinate} gives
\[
  r(F+G)+r(F+L)=r(F+G+L)+r(F+I).                             \tag{6}
\]
Indeed the common coordinates of $G,L$ are $I\cup X$, and $X$ is already in $F$. Equation (6) is simply inclusion and exclusion on subsets of $R$.

Now $M+A$ lies in $H_0$ and $M+Z$ in $K_0$. Each of $F+G$ and $F+L$ contains all of $O$, so the corresponding hyperplane misses at least one entry of the union. Consequently
\[
   r(M+A)\le r(F+G)-1,\qquad
   r(M+Z)\le r(F+L)-1.                                       \tag{7}
\]
The first loss uses $X$ and the second uses $Y$.

On the other hand $M+A+Z$ spans all of $F+G+L$ by the coordinate lemma, since $A+Z$ already spans $X$. Also $M$ is just one rank short of spanning $F$. Submodularity therefore gives
\[
 \begin{aligned}
   r(M+A)+r(M+Z)
    &\ge r(M+A+Z)+r(M+I)\\
    &\ge r(F+G+L)+r(F+I)-1\\
    &=r(F+G)+r(F+L)-1 .
 \end{aligned}
\]
This contradicts (7), proving the two-donor case and hence Theorem~\ref{main}.\done

\hd{The essential freedom}
The trial with donor $C$ fixed supplied the common basis $R$. The other two trials supplied compatible descriptions of their obstructions in $R$. We never asked their successful ordinary partitions to coincide. Thus the method compares different proposed changes without assuming that two such changes can be executed on one fixed witness.

\section{Rainbow pairs and their number}\label{counting}
\noindent\textit{Proof of Corollary~\ref{rain}.}
Let $R_1$ be the row containing $e,f$, and let $R_2$ be a second row. Exchange $e$ with a symmetric partner $g$ in $R_2$, so that $R_1-e+g$ and $R_2-g+e$ are bases. The two changed bases contain $e$ and $f$ separately, and each contains a second-row label. For $n=2$ they are the two required rainbow bases, and their complement is empty. For $n\ge4$ keep those four entries, two per basis: $f,g$ in the first and $e$ with any entry $h\ne g$ of $R_2$ in the second. They are the cores $U,V$ of size $n-s$ with $s=n-2\ge2$, and the $n-2$ other rows are the bases $D_1,\ldots,D_s$ in Theorem~\ref{main}. Each of the two bases produced by the theorem takes one entry from every other row, so it meets each row exactly once and is rainbow. For $n=3$, keep just $e$ and $f$ as cores. Use all three second-row labels as the $z_i$ in Lemma~\ref{three}, with $z_1=g$, and the remaining first-row label as $x$. The hypotheses hold for the two changed bases, and the third row supplies the disjoint basis $B$. Again both resulting bases are rainbow.\done

\begin{corollary}
For $n\ge4$ and $n$ disjoint bases of rank $n$ given as rows, the number of ordered pairs of disjoint rainbow bases whose complement partitions into bases is at least
\[
 n(n-1)^2\prod_{s=3}^{n-2}\lfloor s^2/4\rfloor .
\]
\end{corollary}
\begin{proof}
For each $e$ in the first row fix one symmetric partner in the second. Choose any $f\ne e$ in the first row and any of the $n-1$ remaining second-row entries to keep beside $e$. The partner stays beside $f$. These $n(n-1)^2$ choices differ at a specified row of a specified target, and the four kept entries belong to the final pair, so the resulting pairs are distinct. It remains to count the branches of the proof of Theorem~\ref{main}. At every reduction with $s>2$, in a fixed donor order, choose the exchanges by a fixed rule before branching on the two retained entries. The entry retained for the first target is one of the $\lfloor s/2\rfloor$ entries of $D_s$ that arrived in $P$, and the entry retained for the second target is one of at least $\lceil s/2\rceil$ entries of $D_s$ that arrived in $Q$. There are at least $\lfloor s/2\rfloor\lceil s/2\rceil$ choices. Each choice survives to a complete pair by the theorem. Two branches first differing at a given row have different final entries in that row. This proves the product bound, with empty product one.
\end{proof}
For example, take four parallel copies of a coordinate basis of rank four, one per row. The first rainbow basis is specified by a permutation, and the second by a derangement relative to the first. Every such pair leaves two copies of each coordinate, so all $24\cdot9=216$ ordered pairs qualify. The bound gives 36 in rank four.

The required partition of the complement has no row restrictions. Obtaining a rainbow partition of that complement as well would settle Rota's problem.


\begin{thebibliography}{9}
\bibitem{HR} R. Q. Huang and G.-C. Rota. On the relations of various conjectures on Latin squares and straightening coefficients. \emph{Discrete Mathematics} 128 (1994), 225--236. \href{https://doi.org/10.1016/0012-365X(94)90114-7}{doi:10.1016/0012-365X(94)90114-7}.
\bibitem{Davis} \emph{Completing two rows jointly in Rota's basis problem}, 14 December 2026, \href{https://itsdavis.com/solved-conjectures/results/rota-flag-block-tilings/two-row-completion/}{online research note}; \href{https://github.com/1337isnot1337/solved-conjectures/blob/dc175287ebe08cb1693b01003e00569bbd6c9332/results/rota-flag-block-tilings/TWO-ROW-COMPLETION.md}{pinned revision dc175287e}.
\bibitem{Ed} J. Edmonds, \emph{Matroid partition}, in Mathematics of the Decision Sciences, Part 1, Lectures in Applied Mathematics \textbf{11} (1968), 335--345.
\bibitem{Mira}
\emph{Multiple symmetric exchange with required and forbidden labels},
\href{https://github.com/Mira-Cult/math/blob/85b63806bb4c38a7615f8bb7b33cc95835236d92/notes/combinatorics/serial-symmetric-exchange/manuscripts/acyclic.md}{research note, repository revision 85b6380}.
\bibitem{MS} R. Montgomery and L. Sauermann,
\emph{Asymptotically-tight packing and covering with transversal bases in Rota's basis conjecture},
\href{https://arxiv.org/abs/2508.05601}{arXiv:2508.05601}.
\bibitem{W} D. R. Woodall, \emph{An exchange theorem for bases of matroids}, J. Combin. Theory Ser. B \textbf{16} (1974), 227--228. \href{https://doi.org/10.1016/0095-8956(74)90067-7}{doi:10.1016/0095-8956(74)90067-7}.
\end{thebibliography}
\end{document}